\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimal winning trees for Connect Four have maximum degree at most four},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{rust}{RGB}{153,70,45}
\newcommand{\W}{\mathsf{W}}
\newcommand{\Sg}{\mathsf{S}}
\newcommand{\side}[2]{#1{\to}#2}
\newcommand{\code}[1]{\texttt{#1}}

\title{Minimal winning trees for Connect Four\\ have maximum degree at most four}
\author{Vamshi Jandhyala}
\date{31 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
In Connect Four on a tree, two players alternately claim vertices and the first to own the vertex set of a path on
four vertices wins. Beeler and Keaton called a tree on which the first player wins minimal if she wins on no proper
subgraph, and conjectured that a minimal tree cannot have maximum degree five. We prove that every vertex of a
minimal tree has degree at most four, which settles the conjecture and its form with ``at least five''. The main
step is that on a tree no harder win is needed than the Maker--Breaker one: if the first player wins the
Maker--Breaker game on a tree, and on no proper subtree, then she wins the ordinary game there too. So the minimal
winning trees of the two games are the same. A degree bound for the Maker--Breaker game then finishes the proof. All
of it is formalised in Lean~4 with Mathlib.
\end{abstract}

\section{The conjecture}

Beeler and Keaton \cite{BK26} study Connect Four on graphs. Alice and Bob alternately claim unclaimed vertices of a
finite graph, Alice first, and the first player to own the four vertices of a path $wxyz$ (with $wx,xy,yz$ edges) wins.
If the board fills with no winner the game is a draw. A graph on which Alice has a winning strategy is \emph{minimal} if
she has no winning strategy on any proper subgraph. They classify the minimal trees of diameter at most five and the
minimal trees on which Alice wins in exactly four moves, and all of the latter have maximum degree four
\cite[Theorem~3.3]{BK26}. The smallest example is $K_{1,2}(2;2,2)$ \cite[Theorem~2.2]{BK26}: a centre $x$ with two leaves and two further neighbours
$y_1,y_2$, each carrying two leaves (Figure~\ref{fig:k122}). Every path on four vertices passes through $x$, so Alice
takes $x$. Bob blocks one side, say by playing among $x_1,x_2,y_1$ and the leaves of $y_1$, and Alice takes $y_2$. Now she
needs one of the two leaves of $y_2$ and one of $x_1,x_2,y_1$, and each group still has two free vertices. Whichever
group Bob plays in next, Alice takes the other free vertex of that group, and on her fourth move she takes a vertex of
the other group. Deleting any vertex or edge lets Bob draw, so the tree is minimal, and its centre has degree four. Beeler
and Keaton ask for a degree bound in general and conjecture:

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9,every node/.style={font=\small}]
  \coordinate (x) at (0,0); \coordinate (x1) at (-0.6,1.1); \coordinate (x2) at (0.6,1.1);
  \coordinate (y1) at (-1.8,0); \coordinate (y2) at (1.8,0);
  \coordinate (a1) at (-2.8,0.7); \coordinate (a2) at (-2.8,-0.7);
  \coordinate (b1) at (2.8,0.7); \coordinate (b2) at (2.8,-0.7);
  \draw[thick] (a1)--(y1)--(a2) (y1)--(x)--(y2) (b1)--(y2)--(b2) (x1)--(x)--(x2);
  \foreach \p in {x1,x2,y1,a1,a2,b1,b2} {\fill (\p) circle (2.2pt);}
  \fill[rust] (x) circle (2.8pt); \fill[rust] (y2) circle (2.8pt);
  \node[below=3pt] at (x) {$x$}; \node[below=3pt] at (y2) {$y_2$}; \node[below=3pt] at (y1) {$y_1$};
  \node[above] at (x1) {$x_1$}; \node[above] at (x2) {$x_2$};
\end{tikzpicture}
\caption{$K_{1,2}(2;2,2)$, the smallest minimal tree. After Alice's stones $x$ and $y_2$ (rust) she needs a
leaf of $y_2$ and one of $x_1,x_2,y_1$, with two free choices in each group.}
\label{fig:k122}
\end{figure}

\begin{quote}
\textbf{Conjecture 5.1} \cite{BK26}. Let $T$ be a tree of maximum degree five on which Alice has a winning strategy.
Then $T$ is not minimal.
\end{quote}

We prove more. Call a set $U$ of vertices of a tree $T$ a \emph{subtree} if it induces a connected subgraph, and play
on $U$ means play on the induced subtree $T[U]$.

\begin{corollary}\label{cor:conj}
If Alice wins Connect Four on a finite tree $T$ and on no proper subtree of $T$, then every vertex of $T$ has degree
at most four. In particular a tree with a vertex of degree at least five on which Alice wins has a proper subgraph on
which she wins, so Conjecture~5.1 holds.
\end{corollary}

The second sentence follows from the first because a proper subtree is a proper subgraph. The proof goes through the
\emph{Maker--Breaker} version of the game, in which Alice still wants a path on four vertices but Bob only blocks: his
own paths do not count. Write $\W$ for a win of Alice in this game and $\Sg$ for a win in the ordinary (strong) game.
A strong win is a Maker--Breaker win, since Alice can play the same strategy and ignore Bob's paths. The converse fails
in general, because Bob may complete a path of his own while blocking. On a tree it holds where it matters.

\begin{theorem}\label{thm:main}
Let $U$ be a subtree of a finite tree such that no proper subtree of $U$ is a $\W$ win for Alice. Then for every set
$M\subseteq U$ of vertices given to Alice in advance, if Alice (to move) wins $\W$ on $U$ with $M$, she wins $\Sg$ on $U$
with $M$.
\end{theorem}

\begin{theorem}\label{thm:same}
A subtree is a minimal $\Sg$ win (an $\Sg$ win with no proper subtree an $\Sg$ win) if and only if it is a minimal
$\W$ win.
\end{theorem}

\begin{theorem}\label{thm:degree}
In a minimal $\W$ winning subtree every vertex has at most four neighbours in the subtree.
\end{theorem}

Corollary~\ref{cor:conj} is Theorem~\ref{thm:same} with Theorem~\ref{thm:degree} applied to $U=V(T)$.

The proof of Theorem~\ref{thm:main} was found by OpenAI's Codex; it is a long case analysis around a carefully chosen
first move, and the whole argument is formalised in Lean~4 \cite{MU21} with Mathlib \cite{Mathlib20}
(Section~\ref{sec:lean}). The formal proof differs from the informal one in two small places, described there.

\section{Positions and game facts}\label{sec:facts}

Fix a finite tree $T$. A \emph{target} is the vertex set of a path on four vertices. A \emph{board} is a set
$U\subseteq V(T)$; its targets are those contained in $U$. A \emph{position} $(U,M,B)$ has Alice's stones $M$ (the
\emph{marks}) and Bob's stones $B$ on $U$, Alice to move. When we write $(U,M)$, Bob has no stone on $U$. A position
is $\W$ if Alice wins the Maker--Breaker game from it and $\Sg$ if she wins the strong game; in both games the targets
are those inside $U$, so vertices outside $U$ play no part. A \emph{bonus} at $v$ means $v$ is added to the marks.

For adjacent vertices $a,b$ write $\side ab$ for the set of vertices on $b$'s side of the edge $ab$, so $b\in\side ab$
and $a\notin\side ab$. A target meeting both $\side ab$ and $\side ba$ contains $a$ and $b$.

\textbf{(F1) Monotonicity.} Extra own stones and opponent passes cannot hurt a player: simulate the strategy, giving
the opponent a fictitious stone when he passes or plays on one of his fictitious stones, and spending a prescribed move
that is already one's own on any free vertex. In particular $\W$ persists when the board or the target family grows.

\textbf{(F2) Composite defence.} Suppose some free vertices are paired, $v$ with $m(v)$, and there are regions $X_i$,
meeting each other only in marks, such that every target contains a pair or lies in some $X_i$. If for each $i$ Bob
wins the Maker--Breaker game restricted to $X_i$, with the paired vertices of $X_i$ given to Alice, then Bob wins on
the whole board: he answers a paired vertex with its mate, a move in a region by that region's defence, and anything
else anywhere. With no pairs this says that a board split into separated parts is $\W$ only if one of the parts is.

\textbf{(F3) Pairing.} If $(U,M)$ is $\W$ and $uw$ is an edge of free vertices of $U$, then $U\cap\side wu$ is $\W$ with
a bonus at $u$, or $U\cap\side uw$ is $\W$ with a bonus at $w$. Otherwise Bob pairs $u$ with $w$ and defends each side
with its endpoint given to Alice; a crossing target contains $u$ and $w$. The same holds for a path $x\,a\,d$ with $a$ a
mark of degree two on the board and $x,d$ free, the mark $a$ belonging to both sides.

\textbf{(F4) Choosing a $\W$ move.} If $(U,M)$ is $\W$ on a connected board and no target is complete, there is a
move $w$ that completes a target, or that wins and after which, for every reply $r\ne w$ in $U$, the side of $r$
containing $w$ is still $\W$ with its marks and $w$. Indeed, play the winning move of a minimal connected $\W$
sub-board $Z\subseteq U$ (with inherited marks). A reply $r\in Z$ splits $Z$ into sides at $r$, one of which wins by
(F2); a side not containing $w$ would have won without $w$, contradicting minimality. A reply outside $Z$ leaves $Z$.

\textbf{(F5) Local defence.} Suppose Alice is to move in the strong game, the board is split by her stones into a
part $P$ with no Bob stone and separated parts $O_j$, every target lying in $P$ or in one $O_j$. If Alice has $\Sg$ on
$P$, and for each $j$ Bob, given his stones in $O_j$ and the next move there, has no $\W$ win in $O_j$ (Alice's stones
counting as blocks), then Alice has $\Sg$ on the whole board: she plays her strong game on $P$ and answers each Bob
move in $O_j$ with the corresponding Breaker defence.

\textbf{(F6) Quick positions.} A position is \emph{quick} if Alice has completed a target, can complete one in one
move, or has a move after which she has two different completing moves (a \emph{fork}). Since a target has four
vertices, a quick position is $\Sg$ whenever Bob has at most two stones on the board: he cannot complete a target on
his next move.

If every target of the board meets $M$, Bob can never complete one, and $\W$ implies $\Sg$.

\subsection{Marked edges}

\begin{lemma}[adjacent marks]\label{lem:adj}
Let $(U,M)$ be $\W$ on a connected board, not quick, with two adjacent marks. Then there are marks $a,b$ adjacent to each
other and free vertices $f,g$ with $af,fg$ edges, $g\ne a$, the only neighbours of $f$ in $U$ being $a$ and $g$, and
$U\cap\side fg$ is $\W$ with a bonus at $g$.
\end{lemma}

\begin{proof}
The marked component containing the edge has no path on four vertices, so it is a star; let $a$ be its centre and $b$
a leaf. If the star had two leaves, a free neighbour of a leaf would complete a target, so the marked neighbours of
$a$ other than $b$ are, like $b$, leaves of the board, and every free neighbour $f$ of $a$ creates the residual targets
$\{b,a,f,g\}$ for the further neighbours $g$ of $f$. Since the position is not quick, every such $g$ is free (a marked
$g$ gives a completing move at $f$) and $f$ has at most one of them (two would give a fork at $f$). If no arm $f,g$ has
$U\cap\side fg$ winning with a bonus at $g$, Bob pairs $f$ with $g$ in every arm and defends each side $\side fg$ with
$g$ given to Alice, by (F2): a target through $a$ uses some arm pair $f,g$ (marked neighbours of $a$ are leaves), and a
target inside an arm that uses $f$ uses $g$. This contradicts $\W$.

It remains to choose $a$ when the marked component is a single edge $ab$. If both ends had free neighbours $f$ at $a$ and
$f'$ at $b$, then $\{f,a,b,f'\}$ would be a residual pair; a second free neighbour at either end, or a neighbour of $f$
or $f'$ other than $a,b$, would give a second pair meeting it (or a completing move), hence a fork. So the board would be
the path $f\,a\,b\,f'$ with only the middle marked, which Bob holds by answering $f$ with $f'$. Thus at most one end has
free neighbours, we call it $a$, and $b$ is a leaf of the board.
\end{proof}

In a board rooted at a vertex $r$, call an edge $fg$ of free vertices \emph{downward} if $r\notin\side fg$. If $r$ lies in
the marked star of the lemma, the edge $fg$ it supplies is downward. So a $\W$ position with a marked edge at the root
in which every downward free edge has a failing bonus is quick.

\begin{lemma}[useful child]\label{lem:useful}
Let $(Z,M)$ be $\W$ on a connected board rooted at a mark $v$ whose marked neighbours are leaves of $Z$, and suppose that
for every free child $f$ of $v$ and free child $g$ of $f$ the board $Z\cap\side fg$ loses with a bonus at $g$. Then some
free child of $v$ has a marked child or at least two children. Such a child is called \emph{useful}.
\end{lemma}

\begin{proof}
Otherwise every free child $f$ of $v$ is a leaf or has a single child $g$, which is free, and Bob wins by pairing $f$
with $g$ and defending each $Z\cap\side fg$ with $g$ given, as in Lemma~\ref{lem:adj}.
\end{proof}

\textbf{Edge observation.} If $xy$ is an edge of marks, a free neighbour of $x$ other than $y$ and a free neighbour of
$y$ other than $x$ form a residual pair. Two free neighbours on one side and one on the other give a fork; a marked
neighbour on one side and a free one on the other give a completing move.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

\textbf{The idea.} The strong game differs from the Maker--Breaker game only in that Bob's own paths count, so Alice
must never leave Bob a winning threat. She starts low in the tree, at a vertex $x$ whose subtree already wins with $x$
given and which is minimal with this property. Then the subtrees below $x$ are too weak to win even with a free stone,
and this is what Alice exploits. After her move Bob has few sensible replies. Against most of them Alice has a fork or a
quick win at once. Against the rest she splits the board at one of her stones into a part that still wins the
Maker--Breaker game, where she plays the strong game by induction, and parts where Bob, attacking, cannot even win the
Maker--Breaker game, where she only defends.

We use induction on $|U|$. Every subtree of $U$ inherits the hypothesis that no proper subtree wins $\W$ from scratch,
so the induction hypothesis applies to every proper subtree of $U$, with any marks. Each appeal to it starts a fresh
game in which Bob has no stone on that subtree.

Let $(U,M)$ be $\W$. If it is quick, Alice wins by (F6). If every target meets $M$, she wins by the remark after (F6).

\textbf{Adjacent marks.} If two marks are adjacent, take $a,b,f,g$ from Lemma~\ref{lem:adj}. Alice plays $g$; now
$\{b,a,f,g\}$ threatens, so Bob must take $f$. The board $P=U\cap\side fg$ wins $\W$ with $g$ marked, hence $\Sg$ by
induction. Outside $P$, the vertex $f$ is isolated between Alice's $a$ and $g$, and every other part is a proper subtree
with no Bob stone. It loses $\W$ from scratch by hypothesis, and therefore also loses as a Bob attack with Alice's stones
as blocks. Local defence (F5) finishes. From now on the marks are independent.

\subsection{The opening and the choice of $x$}

Some target $\{a,b,c,d\}$ (path $abcd$) avoids $M$. By (F3) on the edge $bc$, one of its endpoints, call it $r$, is
such that the side of $bc$ away from $r$ wins with its endpoint marked. Root $U$ at $r$. The root is free and has at least
two neighbours in $U$.

For $v\ne r$ write $T(v)$ for $v$ and its descendants (in $U$). For free $v\ne r$ let $B(v)=T(v)$ if the parent of $v$ is
free, and $B(v)=T(\text{parent of }v)$ if the parent is marked; as the marks are independent, $B(v)$ is the component of
$v$ after deleting its nearest free strict ancestor. Call $v$ \emph{live} if $B(v)$ wins $\W$ with a bonus at $v$. The
opening gives a live neighbour of $r$.

Choose a live $x$ minimising $\mu(v)=2|B(v)|+[v\text{ has no child}]$. Two consequences are used throughout.
\begin{itemize}
\item If $w$ is free and $B(w)\subsetneq B(x)$ then $w$ is not live. This applies to every free $w\in T(x)$ other than
$x$ whose parent is free, and in Case~1 below to every free vertex strictly below $x$.
\item If $B(w)=B(x)$, $x$ has no child and $w$ has one, then $w$ is not live.
\end{itemize}
In particular every downward free edge $fg$ inside $B(x)$ has a failing bonus, since $g$ is then free with free parent and
$B(g)=T(g)\subsetneq B(x)$.

Alice opens at $x$. If this completes a target she has won; otherwise let $y$ be Bob's reply.

\textbf{A reply at a free child $y$ of $x$.} By (F3) on the edge $xy$, either $T(y)$ wins with a bonus at $y$, which would
make $y$ live with $B(y)=T(y)\subsetneq B(x)$, or $U\setminus T(y)$ wins $\W$ with $x$ marked. The latter is a proper
subtree, so it wins $\Sg$ by induction. Outside it lies $T(y)$, separated by Alice's $x$; Bob's attack there with his
$y$ fails because even Alice, given $y$ and all the marks, has no $\W$ win on $T(y)\subseteq B(y)$. Local defence
(F5) finishes. This settles a reply at a free child in both cases below.

\subsection{Case 1: the parent $a$ of $x$ is marked}

Then $B(x)=T(a)$. Let $v$ be the parent of $a$, which is free as the marks are independent, and let $u$ be a neighbour of
$v$ other than $a$: the parent of $v$, or if $v=r$ a second neighbour of the root.

\emph{$T(a)$ with $x$ added is quick.} It is $\W$ and has the marked edge $ax$ at its root. Every downward free edge in it
has a failing bonus, so it is quick by the remark after Lemma~\ref{lem:adj}.

\emph{$x$ has a child.} If not, $x$ is a marked leaf of $T(a)$ (with $x$ added), and the other marked neighbours of $a$
do not exist, since $a$'s children are free. By Lemma~\ref{lem:useful} some free child $w$ of $a$ has a marked child or
two children. With $w$ added instead of $x$, Alice wins $\W$ on $T(a)$ by taking $x$: this completes $x\,a\,w\,m$ for a
marked child $m$ of $w$, or forks through two children of $w$. So $w$ is live with $B(w)=T(a)=B(x)$, $w$ has a child and
$x$ has none, contradicting the choice of $x$.

\emph{The replies.} A reply at a free child of $x$ was settled above. A reply outside $T(a)$ leaves the quick win on
$T(a)$, and Bob then has one stone, so (F6) applies. A reply in $T(a)$ at a vertex that is not the only child of $x$
leaves a child $c$ of $x$ that is free or marked; Alice takes $v$, threatening $\{u,v,a,x\}$ and $\{v,a,x,c\}$. This is a
fork, or a completed target if $u$ or $c$ is marked.

\subsection{Case 2: the parent $p$ of $x$ is free}

Then $B(x)=T(x)$. Let $q$ be a neighbour of $p$ other than $x$ (the parent of $p$, or a second neighbour of the root); it
lies outside $T(x)$. Figure~\ref{fig:case2} shows the setting: the pair $q,p$ is an extension on $x$'s side that Bob's
first reply inside $T(x)$ cannot touch, and most replies are met by a fork through it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
  \coordinate (q) at (-1.3,3.0); \coordinate (p) at (0,2.2); \coordinate (x) at (0,1.1);
  \coordinate (a) at (-2.2,0); \coordinate (d) at (-2.2,-1.1);
  \coordinate (c) at (0,0); \coordinate (y) at (-0.5,-1.1); \coordinate (c2) at (0.5,-1.1);
  \coordinate (b) at (2.2,0); \coordinate (g1) at (1.7,-1.1); \coordinate (g2) at (2.7,-1.1);
  \fill[inkblue!10,rounded corners=8pt] (-3.0,1.55) rectangle (3.3,-1.6);
  \node[inkblue] at (2.75,1.3) {$T(x)$};
  \draw[thick] (q)--(p)--(x) (x)--(a)--(d) (x)--(c) (c)--(y) (c)--(c2) (x)--(b) (b)--(g1) (b)--(g2);
  \foreach \v in {q,p,d,c,c2,b,g1,g2} {\fill (\v) circle (2.2pt);}
  \fill[rust] (x) circle (2.8pt); \fill[rust] (a) circle (2.8pt);
  \draw[thick] (y) circle (3pt);
  \node[left] at (q) {$q$}; \node[right=2pt] at (p) {$p$}; \node[right=2pt] at (x) {$x$};
  \node[left] at (a) {$a$}; \node[left] at (d) {$d$}; \node[right=1pt] at (c) {$c_0$};
  \node[below] at (y) {$y$}; \node[above right] at (b) {$b$};
\end{tikzpicture}
\caption{Case 2. Alice holds $x$ and a mark $a$ (rust); $p$ is the free parent of $x$ and $q$ a further neighbour. If a
child $d$ of $a$ is free, taking $p$ threatens both $\{q,p,x,a\}$ and $\{p,x,a,d\}$. A reply $y$ (circled) below a free
child $c_0$ is met by taking a useful child, here $b$ or $c_0$.}
\label{fig:case2}
\end{figure}

\textbf{The lower board.} Consider $T(x)$ with $x$ marked; it is $\W$.
\begin{itemize}
\item[(L1)] If $x$ has a marked child, it is quick, by the remark after Lemma~\ref{lem:adj}.
\item[(L2)] Otherwise all children of $x$ are free, and if the lower board is not complete there is a child $b$ of $x$
such that $T(x)$ with $x$ and $b$ marked is quick against a pass and against any single Bob stone in $T(x)$.
\end{itemize}
For (L2), take a move $w$ from (F4). If $w$ were strictly below a child of $x$, its nearest free strict ancestor $h$ would
lie below $x$, and the reply at $h$ would leave the side of $h$ containing $w$, which is $B(w)$, winning with $w$; so $w$
would be live with $B(w)\subsetneq T(x)$. A completing move $w$ below a child would complete inside $B(w)$, with the same
conclusion. So $w=b$ is a child of $x$. After any reply in $T(x)$ the component of $b$ still wins and has the marked edge
$xb$ at its root, all downward bonuses fail, and the adjacent-marks remark gives a quick position; against a pass, keep a
winning component of some legal reply.

\textbf{(a) A reply outside $T(x)$.} With (L1), Alice wins at once by (F6). With (L2), Alice plays $b$; after Bob's next
stone the position is quick, by (L2) if the stone is in $T(x)$ and against a pass otherwise, and Bob has two stones.

\textbf{(b) A reply at a free child of $x$} was settled above.

\textbf{(c) A reply below a marked child $a$ of $x$.} All children of $a$ are free. If one of them, $d$, is not Bob's,
Alice takes $p$ and forks through $\{q,p,x,a\}$ and $\{p,x,a,d\}$ (or completes, if $q$ is marked). Otherwise Bob took
the only child $d$ of $a$. Apply (F3) to the path $x\,a\,d$ with the degree-two mark $a$: the side with $a$ and $d$ is
$T(a)=B(d)$, which loses with a bonus at $d$ because $T(a)\subsetneq T(x)$. So $U\setminus T(d)$ wins $\W$ with $x$
marked, hence $\Sg$ by induction, and $T(d)\subseteq B(d)$ is defended as in the reply at a child.

\textbf{(d) A reply $y$ strictly below a free child $c_0$ of $x$.} We may suppose the position is not quick.
\begin{itemize}
\item Every marked child $a$ of $x$ is a leaf: a child $d$ of $a$ would let Alice fork at $p$ through $q$ and $d$.
\item So by Lemma~\ref{lem:useful} on the lower board, $x$ has a useful free child $b$.
\end{itemize}
\emph{If $b\ne c_0$,} Alice takes $b$. The vertices $p$ and $c_0$ are free neighbours of $x$, and $b$ has a marked child
or two children, which Bob has not touched since they lie in $T(b)$. By the edge observation on $xb$, after any Bob
stone Alice completes or forks, and Bob has two stones.

\emph{If $b=c_0$,} Alice takes $c_0$. Let $z$ be Bob's next stone.
\begin{itemize}
\item \emph{$c_0$ still has a child $c$ that is not Bob's.} If $x$ has a marked leaf $\ell$, Alice completes
$\{\ell,x,c_0,c\}$. Otherwise suppose another child $b'\ne c_0$ of $x$ has a child $b''$. The paths $q\,p$ and $b''\,b'$ are
disjoint extensions on $x$'s side of $xc_0$, untouched by $y$, and $z$ meets at most one. Taking $p$ (threats $q$ and
$c$) or $b'$ (threats $b''$ and $c$) is a fork. In the remaining case every child of $x$ other than $c_0$ is a free leaf.
Then the child $b$ of (L2) is $c_0$: for any other child, Bob's reply at $c_0$ would leave around $x$ only a star, which
contains no target. So $T(x)$ with $x,c_0$ is quick against $y$, read as Bob's reply to $c_0$ in the lower board. If $z$ is
outside $T(x)$ this quick position stands; if $z$ is inside, $p$ and $q$ are untouched and Alice forks at $p$ with threats
$q$ and $c$.
\item \emph{Every child of $c_0$ is Bob's.} As $c_0$ is useful with no marked child, it has exactly two children, $y$ and
$z$, both free in the original position. Their parent $c_0$ is free there, so $B(y)=T(y)$ and $B(z)=T(z)$ are proper
parts of $T(x)$, and neither $y$ nor $z$ is live. Hence Bob's attacks on $T(y)$ and $T(z)$ fail, even though Alice's marks
there count as Bob's in the test. By (F3) on the edge $xc_0$ before the opening, $U\setminus T(c_0)$ wins $\W$ with $x$
marked (the other side would make $c_0$ live), so it wins $\Sg$ by induction. Alice's $c_0$ separates it from $T(y)$
and $T(z)$, and local defence (F5) finishes.
\end{itemize}
This completes the proof of Theorem~\ref{thm:main}.

\section{Proof of Theorem~\ref{thm:degree}}\label{sec:degree}

Let $U$ be a minimal $\W$ subtree and $v\in U$ with at least five neighbours in $U$; we derive a contradiction. For a
neighbour $b$ of $v$ the \emph{arm} of $b$ is $U\cap\side vb$. Its \emph{arm game} is the Maker--Breaker game on the arm
with the targets inside it together with the pairs $\{b,c\}$ for the children $c$ of $b$. Its \emph{hub game} is played
on the arm with $v$ added, with the targets inside it together with the triples $\{v,b,c\}$. Call $b$ \emph{active} if
Alice, moving first, wins its arm game. A target through $v$ contains $v$, a neighbour $b$ and a child $c$ of $b$, so
it contains the pair $\{b,c\}$ and the triple $\{v,b,c\}$.

For a neighbour $e$ of $v$ the set $U\cap\side ev$ (everything but the arm of $e$) is a proper subtree, so it is not a
$\W$ win. In each case below either Alice wins on such a set for a suitable $e$, or Bob wins on $U$ itself; both are
contradictions.

\textbf{Spare vertices.} Let $s_1,s_2$ be two further neighbours of $v$ in the board. A completed pair $\{b,c\}$ with
$v$ Alice's, or a completed triple $\{v,b,c\}$, becomes a target with any one spare: $s\,v\,b\,c$. So Alice plays the
arm (or hub) game, ignoring moves elsewhere as passes (F1). If Bob takes a spare, she takes the other one at once and
resumes; if she completes a pair or triple while both spares are free, Bob can block only one of them.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
  \coordinate (v) at (0,0);
  \coordinate (b1) at (-2.2,1.2); \coordinate (b2) at (2.2,1.2);
  \coordinate (s1) at (-1.1,-1.5); \coordinate (s2) at (1.1,-1.5); \coordinate (e) at (0,1.8);
  \fill[inkblue!12] (-2.2,1.2) ellipse (1.1 and 0.75); \fill[inkblue!12] (2.2,1.2) ellipse (1.1 and 0.75);
  \fill[gray!15] (0,2.5) ellipse (0.8 and 0.6);
  \draw[thick] (v)--(b1) (v)--(b2) (v)--(s1) (v)--(s2);
  \draw[dashed,gray] (v)--(e);
  \foreach \p in {b1,b2,s1,s2} {\fill (\p) circle (2.2pt);}
  \fill[gray] (e) circle (2.2pt);
  \fill[rust] (v) circle (2.6pt);
  \node[below=3pt] at (v) {$v$};
  \node[below left] at (b1) {$b_1$}; \node[below right] at (b2) {$b_2$};
  \node[below] at (s1) {$s_1$}; \node[below] at (s2) {$s_2$};
  \node[right] at (e) {$e$};
  \node at (-2.2,1.75) {active arm}; \node at (2.2,1.75) {active arm};
  \node[gray] at (0,2.85) {dropped};
\end{tikzpicture}
\caption{The first case of Theorem~\ref{thm:degree}. Alice takes $v$ and plays an active arm Bob has not touched; a
completed pair $\{b_i,c\}$ in it becomes the target $s\,v\,b_i\,c$ with a free spare. The arm of a fifth neighbour $e$
is never used.}
\label{fig:degree}
\end{figure}

\textbf{Two active arms.} Suppose $b_1\ne b_2$ are active. Choose spares $s_1,s_2$ and a fifth neighbour $e$, all
different (Figure~\ref{fig:degree}). On $U\cap\side ev$ Alice takes $v$. If Bob's reply is a spare she takes the other; in
any case Bob's stones so far miss one of the two arms, and she plays that arm game as above.

\textbf{At most one active arm.} Choose $b_1$ so that no other neighbour is active (an active one if there is one). If
the hub game of $b_1$ is a win for Alice, choose two spares and a fourth neighbour $e$, all different from $b_1$, and play
the hub game on $U\cap\side ev$ with the spare rule. If the hub game of $b_1$ is lost, Bob defends the hub board of $b_1$
and every other arm separately with their games, by (F2) with these regions and no pairs. Every target of $U$ lies in an
arm, in the hub board, or passes through $v$, where it contains a pair $\{b,c\}$ of an arm $b\ne b_1$ or the triple
$\{v,b_1,c\}$. So $U$ is not a $\W$ win, contradicting its minimality.

\section{Proof of Theorem~\ref{thm:same} and of the corollary}

If $U$ is a minimal $\W$ win, Theorem~\ref{thm:main} with $M=\varnothing$ makes it an $\Sg$ win, and a proper subtree
winning $\Sg$ would win $\W$. Conversely, let $U$ be a minimal $\Sg$ win. It is a $\W$ win, so by finiteness it contains a
minimal $\W$ winning subtree $U'$, which wins $\Sg$ by the first part; minimality of $U$ gives $U'=U$.

For Corollary~\ref{cor:conj}, a tree on which Alice wins and on no proper subtree is a minimal $\Sg$ win, hence a minimal
$\W$ win, and Theorem~\ref{thm:degree} with $U=V(T)$ bounds every degree by four.

\begin{remark}
The bound is sharp: the minimal trees of \cite[Theorem~3.3]{BK26} have maximum degree four. By Theorem~\ref{thm:same}
the minimal winning trees can be recognised with the Maker--Breaker game alone, which, unlike the strong game, is
monotone under adding vertices. Whether they have a structural description at maximum degree three and four, as the
authors ask, remains open.
\end{remark}

\section{Formal verification}\label{sec:lean}

The results are proved in Lean~4 (v4.36) with Mathlib, without \code{sorry}; the main theorems depend only on the
axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The games are defined inductively:
\code{MB H A B} (Maker owning $A$, to move, wins against Breaker owning $B$ on targets $H$) and \code{SW H A B} (the same for
the strong game, where the opponent wins by completing a target and a full board is a draw). A sub-board $U$ is played by
restricting the targets to those inside $U$ and giving the other cells to Bob. Connectedness of a vertex set is
expressed through sides of edges, and targets are the sets $\{a,b,c,d\}$ for paths $abcd$.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean name \\
\midrule
Corollary~\ref{cor:conj} & \code{conjecture\_5\_1}, \code{conjecture\_5\_1\_subgraph} \\
Theorem~\ref{thm:main} & \code{good\_of\_min} \\
Theorem~\ref{thm:same} & \code{minS\_iff\_minW} \\
Theorem~\ref{thm:degree} & \code{MinW.deg\_le} \\
Lemmas~\ref{lem:adj} and~\ref{lem:useful} & \code{adjacent\_marks}, \code{useful\_child} \\
(F2), (F3), (F4), (F5) & \code{defence}, \code{edge\_pairing}/\code{mark\_pairing}, \code{comp\_rule}, \code{local\_defence} \\
\bottomrule
\end{tabular}
\end{center}

\code{conjecture\_5\_1\_subgraph} states the conjecture with minimality over all subgraphs (a graph $G'\le G$ played on a
vertex set $S$, proper unless it is all of $G$). The formal proof departs in two places from the informal proof in Codex's
report, on which the account above is based. The live vertex $x$ minimises $\mu$ rather than being a deepest live vertex with tie rules; every
comparison ``deeper'' becomes $B(w)\subsetneq B(x)$, and the rule preferring a free parent is not needed, because Case~1
only uses a neighbour of $v$ other than $a$. In Theorem~\ref{thm:degree} the spare neighbours keep their arms and one
whole arm is dropped, so the smaller board is visibly a subtree. Ten deliberately false variants of the statements (for
instance degree at most three, a single spare, or the induction without its minimality hypothesis) were each rejected
by Lean.

\section*{Acknowledgements}

The author used AI tools in this work. OpenAI's Codex (gpt-6.3-astra) found the proof of Theorem~\ref{thm:main} and the
degree argument, in three rounds, with supporting computations on all trees up to twelve vertices. Anthropic's Claude
(Opus 5.5) checked the proof by hand, wrote the Lean formalisation and drafted the text. The author is responsible for the
content.

\end{document}